\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,tikz}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=sea,urlcolor=teal]{hyperref}
\definecolor{deep}{HTML}{143D52}
\definecolor{sea}{HTML}{087976}
\newtheorem{thm}{Theorem}

\newtheorem{lem}[thm]{Lemma}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}

\let\Sp\relax
\newcommand{\Sp}{\operatorname{Sp}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}

\allowdisplaybreaks[2]
\title[Integral monodromy on two equality strata]{Integral monodromy on the two one-parameter Hulek--Verrill strata and a uniform congruence level for symmetric sections}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Integral monodromy on the two one-parameter Hulek-Verrill strata and a uniform congruence level for symmetric sections}}
\begin{document}
\begin{abstract}
The residual group on each one-parameter equality stratum of the Hulek--Verrill threefolds is arithmetic, even when one requires trivial action on the elliptic factors. The joint image is arithmetic for $5+1$ and has infinite index for $3+3$. In the second case the elliptic image is a fibre product over a free group of rank two. The residual calculation uses two independent orthogonal transvections on parabolic cohomology. For smooth intersections of $r+1$ symmetric bilinear forms on $\PP^r\times\PP^r$, $r\ge4$ even, the integral image on the full middle lattice contains every symplectic automorphism commuting with exchange and congruent to the identity modulo $32$. We determine the discrete image and its two-adic closure as inverse images of the same finite group from one pencil.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\noindent{\small\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{.26\linewidth}p{.54\linewidth}r@{}}
\toprule
Hypotheses & Conclusion & Proof\\\midrule
Five equal labels & Arithmeticity with trivial elliptic action and in the joint product. & \hyperref[sec2]{\S\ref*{sec2}}\\
Two triples & Arithmetic residual group and an infinite-index joint image. & \hyperref[sec3]{\S\ref*{sec3}}\\
Symmetric sections & The integral image and its two-adic closure are determined modulo $32$. & \hyperref[sec4]{\S\ref*{sec4}}\\
\bottomrule
\end{tabular}\par}
\medskip
\section{The one-parameter strata}\label{sec1}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\node (a) at (0,1.6) {$U$};
\node (b) at (3,1.6) {$Z$};
\node (v) at (1.5,0) {$V$};
\draw[deep,thick] (v)--node[left] {$-12$} (a);
\draw[deep,thick] (v)--node[right] {$-144$} (b);
\draw[sea,very thick,dashed] (a)--node[above] {orthogonal} (b);
\node at (7.9,1.82) {$0\qquad 1\qquad 9\qquad \infty$};
\node at (7.9,-.14) {$0\qquad 1\quad 1/9\quad \infty$};
\node (c) at (7.9,.84) {$\pi_1(\PP^1-\{0,1,\infty\})$};
\draw[->,thick,sea] (7.9,1.57)--(c);
\draw[->,thick,sea] (7.9,.15)--(c);
\end{tikzpicture}
\caption{Two triples of equal coefficients. Left, the increments along $V$ of the two transported directions have the displayed coefficients, and the directions are independent modulo coboundaries. Right, filling one puncture on each elliptic base leaves a common infinite quotient.}
\end{figure}

Use the smooth reciprocal compactification of
\[
                   \sum_{i=1}^6 x_i=\sum_{i=1}^6\phi_i/x_i=0
\]
in the projective torus, with parameters nonzero and off every signed sum of their square roots. Take the two tuples $(1,1,1,1,1,t)$ and $(1,1,1,t,t,t)$. We use the labelled base. Removing additional points has no effect on monodromy. The middle cohomology splits rationally into the rank-four residual local system $W$ of Hodge numbers $(1,1,1,1)$ and Tate twists of elliptic systems. In the first family the elliptic system is $H^1(E_t)$ with multiplicity four, and in the second the systems are $H^1(E_t),H^1(E_{1/t})$, both with multiplicity two, where
\[
       E_s:\quad (x+y+z)(xy+yz+zx)=sxyz.
\]
For the splitting, use the small resolution of Hulek and Verrill \cite[Proposition 4.8 and \S5]{HV}. The exclusion on the square roots gives $h^{2,1}=5$, so the middle rank is twelve. Each consecutive pair $i,j$ within an equal block gives the ruled surface $x_i+x_j=0$. Its base is the elliptic curve given by the remaining four labels, which gives the pencils above after scaling. Taking the ruling over a loop in the base gives a middle class. On consecutive pairs in a block of size $m$ the pairing is the curve pairing times the negative Cartan matrix of $A_{m-1}$ after choosing signs \cite[Lemmas 5.8--5.10]{HV}. Indeed the normal degree on a ruling is $-2$ by adjunction, neighbouring pairs meet along the base with a permutation of labels, and disjoint pairs have zero intersection. The loops can avoid the finitely many boundary points. In particular different blocks are orthogonal. Inverting the Cartan matrices splits off eight dimensions over $\Q$. Their orthogonal complement $W$ contains the holomorphic form. This is also the sign summand of \cite{E}, as follows here from irreducibility below. Each generating pair surface is fixed on the base by its transposition, so its contribution is orthogonal to the sign summand, which contains the residue form. The question here is the integral group. A supported group is the image of the kernel of the other projections. Lattices on rational summands may be changed up to commensurability.

\begin{thm}
For each family the supported group on $W$ has finite index in the integral symplectic group. For $5+1$ the joint group has finite index. For $3+3$ the joint group is of finite index in the product of the residual lattice group with the following fibre product:
\[
 \pi_1(\PP^1-\{0,1,9,\infty\})
    \ \mathop{\times}_{\pi_1(\PP^1-\{0,1,\infty\})}\
 \pi_1(\PP^1-\{0,1,1/9,\infty\}).
\]
Use the elliptic representations in this formula, with the second parametrized by $1/t$. In particular the joint group on $3+3$ has infinite index in the full product of integral groups.
\end{thm}

Indeed the elliptic pencil is the equal-mass sunset pencil, modular for $\Gamma_1(6)$ \cite[Section 4]{BV}. The projective monodromy identifies the fundamental group of the four-punctured sphere with this torsion-free modular group in $\mathrm{PSL}_2$. In particular the integral representation is faithful. For $3+3$ the common base is the five-punctured sphere obtained by deleting both $9$ and $1/9$. The two maps kill respectively the normal closures of the two different meridians. For normal subgroups $A,B$ of any group $\Pi$, the image in $\Pi/A\times\Pi/B$ is the fibre product over $\Pi/(AB)$: a difference in $AB$ permits a common lift. Here the latter quotient is free of rank two. The infinite index persists on finite coverings. It remains to prove the supported assertion.

\section{Five equal coefficients}\label{sec2}

We use the matrices of Candelas, de la Ossa, Elmi and van Straten \cite[Section 3.4]{C}, with the identification of the rational matrices in Dummigan \cite[Lemma 3.1]{D}. Dummigan's lemma uses the denominator bound and the computation of the transition matrices in his Section 3. We use only the rational matrices there, independently of the integral basis conjecture in his Section 2 and the modularity question in his Section 7. Use their parameter $1/t$ and $\kappa=1$. The quotient by the cyclic group of order ten gives the same rational rank-four variation. Indeed pullback by the dominant rational map, using a resolution of its graph, is nonzero on the holomorphic three-form. Projection to $W$ is still nonzero there, and the quotient variation is irreducible by the calculation below. The map is therefore an isomorphism by equality of ranks. This argument works over a common smooth open and also after a finite base change, since the connected monodromy stays irreducible.

In the column convention of \cite{C}, the directions at $1/25$ and $1$ are
\[
           v=(0,0,1,0)^t,\qquad w=(2,-3,5,2)^t.
\]
For their matrix at infinity one finds
\[
 \begin{pmatrix}
 31&17&-19&42\\-60&-35&42&-96\\60&30&-29&60\\30&16&-17&37
 \end{pmatrix}w=(0,3,5,1)^t .
\]
This vector and $v$ are independent and orthogonal for the form pairing positions one and three, two and four. For density take in addition $w$ and the image $(3,-6,1,1)^t$ of $v$ under the matrix at zero. In the order $v,w,M_\infty w,M_0v$ the pairing matrix has upper entries $-2,0,-3,1,-4,-6$ and Pfaffian $9$. Hence these four directions span and the nonorthogonality graph is connected. The Lie algebra contains their squares by taking powers of the transvections. Brackets give the mixed symmetric products along edges, then along paths by taking a bracket with the next square and subtracting the known edge term. Thus it contains the entire symplectic Lie algebra. Consequently the residual projection is arithmetic by the transvection criterion of Bajpai, Dona and Nitsche \cite[Lemma 1]{BDN}. If a different lattice is used, intersect first with the standard lattice group and take positive powers of the two transvections. At $t=25$ the elliptic curve is smooth. The supported subgroup is therefore normal in the arithmetic projection and contains a transvection. It has finite index by the normal subgroup theorem of Margulis \cite{M}. Alternatively conjugate the supported transvection by a power of an integral symplectic shear taking its direction towards a second vector of a rational Lagrangian, and apply the same criterion to the supported subgroup, which is dense by normality.

\section{Three equal coefficients twice}\label{sec3}

Normalize the sums in the two triples to $1,-1$, negating the second triple. If the reciprocal sum in the first is $s$, the reciprocal sum in the negated second is $s/t$. Thus the threefold is birational to a fibre product of the two cubic pencils. Over the $s$-line punctured at $0,t,9t,1,9,\infty$ put
\[
               \mathcal V=H^1(E_s)\otimes H^1(E_{s/t}).
\]
We claim that $W$ identifies with the parabolic cohomology
\[
         H^1_{\rm par}(\mathcal V)=\im(H^1_c(\mathcal V)\to H^1(\mathcal V)).
\]
Here cohomology is taken on the punctured line. To see this, resolve the graph to a smooth compactification of the product. Pullback and pushforward along the graph preserve the nonzero holomorphic top form by birationality. Restriction to the smooth product over the open line still detects this form since the kernel is supported in positive codimension. The Leray sequence has only columns zero and one. The zero column in degree three vanishes since neither elliptic system has invariants. The two constant summands of relative degree two contribute only weight four to degree three, leaving the tensor summand. The image of the pure classes there is parabolic: the local residue at a puncture factors through the coinvariants with twist $(-1)$, of weight at least four by the monodromy weight filtration for this semistable tensor product. Equivalently use the lowest weight description of parabolic cohomology \cite{Z}. The resulting morphism from $W$ is nonzero. Its target is irreducible by the calculation below. The invariant dimensions at the six punctures are all two, including $0,\infty$ where two nontrivial unipotents are tensored. There are no global invariants by the two independent first-factor meridians. The parabolic dimension is $6\cdot2-2\cdot4=4$ by the Euler formula, so surjectivity will prove the claim.

\subsection*{The elliptic matrices}

For clarity we derive the rational matrices needed here. Take positively oriented consecutive loops in the order $0,1,9,\infty$ with product one. Use row cocycles below. Up to simultaneous conjugation we may use
\[
 A=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&0\\-6&1\end{pmatrix},\qquad
 C=\begin{pmatrix}-5&2\\-18&7\end{pmatrix},\qquad D=(ABC)^{-1}.
\tag{1}
\]
We give the trace check to fix the path conventions. In the chart $z=-1$ the sum $l=x+y$ gives a double cover with four branch values
\[
             0,\quad 1-s,\quad
       l_\pm=\tfrac12(5-s\pm\sqrt{(s-1)(s-9)}).
\]
This follows from $xy=l(l-1)/(l-1+s)$. At zero the pair $1-s,l_-$ meets to first order, giving a square of a twist. At one the pair $0,1-s$ gives a square and the other pair a single twist on the same homology line. At nine there is one twist. At infinity the cubic is a triangle with base points at the vertices, and the monodromy is unipotent. One can also see unipotence from the branch values: one small root tends to zero, the large root and $1-s$ meet at infinity, and the model has a single-valued holomorphic differential after scaling by an integral power of the parameter (at a fixed general $l$ the discriminant of the quadratic in $x,y$ tends to $l^2$). Thus the two lifted twists have no extra deck involution.

For $0<s<1$ the consecutive arcs for zero and one have one common endpoint, so their lifts meet once. For $1<s<9$ the roots $l_\pm$ are conjugate on the circle of radius two. At $s=3$ the arc for one joins them on the right of zero. The arc for nine joins them on the left of zero and to the right of $1-s$. Indeed while $s$ decreases from nine to three the negative real branch point stays to the left of the vertical chord, and while $s$ increases from one to three the chord stays to the right of zero. The two arcs can therefore be taken disjoint in their interiors, enclosing just zero. Their lifts meet twice with equal sign. In a double cover the two endpoint signs agree when the intervening disc contains one further branch point: continuation along its two sides then interchanges sheets, reversing the second endpoint sign from the empty-disc case. These are the intersection numbers for consecutive loops, computed inside a disc containing just the corresponding pair of parameter punctures. Thus $\tr(AB)=-4$ and $\tr(BC)=-10$ by the transvection product formula. Normalize the first two matrices using their distinct fixed lines. Write the diagonal of $C$ as $1+r,1-r$. Its upper right entry is two by the second trace, its lower left is $-r^2/2$, and $\tr(ABC)=2$ gives $(r+6)^2=0$. This proves (1).

\subsection*{Two transported directions}

Start with $0<t<1/9$. Put $I=I_2$ and take the six matrices in order
\[
 M=(A\otimes A,\ I\otimes B,\ I\otimes C,\ B\otimes I,\ C\otimes I,\ D\otimes D).
\]
A parabolic cocycle is a list of rows $a_i\in\mathrm{row}(M_i-1)$ with
$\sum_i a_i M_{i+1}\cdots M_6=0$, modulo lists $(b(M_i-1))_i$. The rule on words is $a(uv)=a(u)M(v)+a(v)$. A half twist $s_i$ on positions $i,i+1$ changes $(R,S)$ to $(S,S^{-1}RS)$ and changes the two rows by
\[
               (a,b)\longmapsto(b,\ aS+b(1-S^{-1}RS)).
\tag{2}
\]
This follows by sending the loops to $v,v^{-1}uv$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.6cm,y=.85cm,font=\small]
\foreach \x/\t in {0/0,1/t,2/{9t},3/1,4/9}{
\node at (\x,3.45) {$\t$};}
\draw[deep,thick] (0,3)--(0,0) (3,3)--(2,2)--(1,1)--(1,0) (4,3)--(4,2)--(3,1)--(2,0);
\draw[sea,very thick] (1,3)--(1,2)--(2,1)--(3,0) (2,3)--(3,2)--(4,1)--(4,0);
\node[right] at (4.25,2.5) {$t=1/9$};
\node[right] at (4.25,1.5) {$t=1$};
\node[right] at (4.25,.5) {$t=9$};
\end{tikzpicture}
\caption{The order on the real $s$-line. Resolve each crossing by a half circle in the parameter line on the side giving (2). A loop at the last crossing returns along the inverse of the preceding path.}
\end{figure}

Let $T_-,T_+$ denote the monodromies about $1/9$ and $9$. We derive the two transvections directly from (2). At a crossing the two operators commute and are nontrivial unipotents on separate factors. The first increment for a full twist is $a(S-1)-b(R-1)$, lying in the intersection of the two row images, of dimension one. The second increment is its negative by the cocycle relation. Nonvanishing follows below. For the first use $s_3^2$. For the second use the word, read left to right,
\[
              (s_3s_2s_4)\ s_3^2\ (s_3s_2s_4)^{-1}.
\]
Indeed the moving points are $t,9t$ and each preceding crossing can be bypassed on the same side. In the two-collision passage at one the two half twists have disjoint supports. A circuit about zero gives the full twist $(s_1s_2)^3$ of the first three positions, choosing its orientation accordingly. This twist conjugates their matrices by $A\otimes ABC$. To restore the whole tuple multiply every resulting row on the right by $I\otimes D$. This is the coefficient transport up to scalar: conjugation on the first tensor factor there is trivial on the first three positions, and $I\otimes D$ commutes with the last three. The ambiguity is scalar since the common commutant of $M$ is scalar by (1). Only the transported direction is needed.

Here are short certificates, with the six rows of a cocycle given in the indicated order. Put
\[
               V=(0,0,(-3,1,0,0),(3,-1,0,0),0,0).
\]
It satisfies the cocycle conditions. Let $U$ be its full twist about zero with the above correction and put $Z=(T_+-1)V$, writing operators on the left. Formula (2) gives
\[
\begin{array}{c|rr}
 i & U_i & Z_i\\\hline
 1 &(0,-3,-3,-1)&0\\
 2 &(-12,0,0,0)&(-36,0,-12,0)\\
 3 &(-21,7,-3,1)&(-216,72,-72,24)\\
 4 &(-3,2,0,0)&0\\
 5 &0&(-36,0,12,0)\\
 6 &0&0
\end{array}
\]
and
\[
              (T_--1)Z=-144 V,\qquad (T_+-1)U=0.
\]
For independence stack the four coboundaries in coordinate order followed by $V,U,Z$, using the six consecutive blocks of four entries. Columns $2,4,5,7,9,11,14$ give determinant $7776$. Thus $V$ is the first transvection direction and $Z$ the second. The conjugate of the first by the circuit about zero has direction $U$, independent of $Z$ and fixed by the second transvection. Hence the directions $U,Z$ are orthogonal for the alternating form on parabolic cohomology, obtained by cup product with the tensor pairing. To see density directly take also $U'$ obtained from $U$ by the same corrected full twist. Adding this row and column $17$ to the preceding minor gives determinant $419904$, and $(T_--1)U=-12V$, $(T_--1)U'=-60V$. Thus we have four transvection directions spanning the space with connected nonorthogonality graph. As above their squares generate the symplectic Lie algebra. This proves irreducibility and the identification with $W$. Apply \cite{BDN} to obtain residual arithmeticity.

The two original transvections do not commute since $(T_--1)Z\ne0$. Their commutator acts trivially on both elliptic factors. It is noncentral on $W$, since central commutation up to sign between two unipotents forces the plus sign by trace. The normal subgroup theorem again gives finite index for the supported residual group. The kernel and image now give the stated joint result.

\section{The integral image on a symmetric section}\label{sec4}

Let $r\ge4$ be even. In $\PP^r\times\PP^r$ take the smooth common zero locus $Z$ of $r+1$ general symmetric bilinear forms. Let $\sigma$ exchange the factors. Work on the full affine parameter complement. Write $L=H^{r-1}(Z,\Z)$ with its unimodular alternating form, and
\[
                  G=\{g\in\Sp(L\otimes\Z_2):g\sigma=\sigma g\}.
\]
Use $G(j)$ for the kernel modulo $2^j$ on $L$ itself. Write $G_\Z$ for the corresponding centralizer on $L$. The two sign lattices $L_\pm$ need not split $L$ over $\Z$, since the projectors divide by two. Thus the congruence condition below is imposed on $L$ itself. The finite-index and odd-level argument in \cite{I} gives an unspecified two-power level. We include it here and bound that level uniformly.

Choose one general affine line of systems in the full parameter space. From a regular value join the critical values by distinguished paths and transport the vanishing spheres to $L$. In the following finite formula put $T_x(y)=y+\langle y,x\rangle x$. Reduce the vectors and the form modulo $32$. Let $F$ be the finite group generated by
\[
             T_d\quad\text{for a diagonal node},\qquad
           T_cT_{\sigma c}\quad\text{for each exchanged pair}.
\tag{3}
\]
The two spheres of a pair are orthogonal. Inverting a generator has no effect.

\begin{thm}
The integral monodromy group is
\[
                    \{g\in G_\Z:g\bmod32\in F\}.
\]
It maps onto the product of the symplectic groups of the two signs modulo every odd integer. Its two-adic closure is
\[
                        \{g\in G:g\bmod32\in F\}.
\tag{4}
\]
In particular its determination uses a single pencil with finite coefficients. The same level works for all even $r\ge4$.
\end{thm}

This is a finite description of the image by geometric data. The group $F$ is specified by generators. Its order and abstract isomorphism type are not inputs. For example the vectors in (3) can be obtained by inclusion of middle cycles in disjoint Milnor balls and parallel transport along the chosen arcs. This uses ordinary homology modulo $32$, since middle homology is free and the preceding group is torsion free by Lefschetz. Equivalently use the homology maps of the inclusions of both end fibres into the smooth proper family over each closed transport arc. Both maps are isomorphisms. One may take algebraic coefficients, piecewise semialgebraic paths and compatible finite triangulations. This specifies the finite input without knowing any integral monodromy group in advance.

\subsection{Vanishing spheres and the odd levels}
\begin{lem}
Suppose a polarized family over the complement of a discriminant has two marked ordinary nodes in disjoint balls at one parameter. Suppose that each local smoothing function is submersive, and the general point of each marked branch has only its indicated node or orbit of nodes. One may take meridians in a single nearby fibre with the indicated local directions. The two sets of directions are orthogonal. In odd fibre dimension $q>1$, if the smoothing differentials are independent and a relative canonical form is a unit at both nodes, their vanishing cycles are independent. For $q=1$ it suffices that two residue numerators separate the two nodes.
\end{lem}
\begin{proof}
Shrink to a polydisc with transverse Milnor ball boundaries. Inside a ball the discriminant is just $t=0$ in a smoothing coordinate. Its sphere line has trivial local monodromy in odd dimension, and inclusion in compact homology commutes with transport. The complement of all bad parameters in the polydisc is connected. Choose paths there to meridians at general points on the designated branches. Other components at the special parameter do not enter this construction. In particular the paths need not be straight segments. Disjoint representatives give zero intersection.
In Morse coordinates the integral of a canonical residue over the sphere is
\[
 t^{(q-1)/2}(a\,s(P)+O(\|u\|)),\qquad a\ne0,
\]
where $s$ is its numerator, $u$ denotes all base coordinates centred at the given parameter, and $P$ is the node. Substitute $z=\sqrt t\,w$ and integrate on the real unit sphere. Odd terms integrate to zero and contraction of the volume by the radial vector has nonzero integral. A relation at one nearby regular parameter persists as a relation of germs. For $q>1$ the leading powers of independent linear forms are independent, and for $q=1$ the evaluation matrix suffices. This works for any number of independent smoothing parameters, as well as on a larger deformation space used only to test the cycles.
\end{proof}

\begin{proof}[Proof of the integral image theorem]
Put $d=r-1$. The middle lattice is free and unimodular by integral weak Lefschetz, the universal coefficient sequence and duality. Write $\Gamma$ for the discrete monodromy group. We give the geometric arguments of \cite{I} in the form needed here.

Use the affine space of ordered systems. The divisorial degenerations are a diagonal node and an exchanged pair of nodes. For the first, imposing the $r+1$ values on the diagonal and varying the point gives an irreducible incidence. The symmetric gradients there have rank $r$ generally and the remaining antisymmetric quadratic form is arbitrary. Two diagonal points impose independent values. Off the diagonal the symmetric product map is immersive, so the incidence marked by a point and a vanishing linear combination of gradients is irreducible. Cut first by $r$ general equations. The resulting $r$-fold $B$ is smooth and meets the diagonal in finitely many transverse points. Off them its exchange image is smooth. At $(e_0,e_1)$ a form with radical $\langle e_0,e_1\rangle$ and nonsingular complementary block has Hessian of rank $2r-2$ on the tangent space of the ambient product. General first equations through this point impose arbitrary tangent cuts. The remaining $r$-space can have nondegenerate restriction. This is open in the irreducible incidence of the first equations and the marked point, dominant over those equations. The dual is therefore a hypersurface. Biduality gives one general smooth tangency downstairs and separates the dual from the hyperplanes through diagonal images. This describes all generic meridians. Rank-deficient systems without an isolated generic tangency do not introduce another divisor by the same marked incidences.

\smallskip
\noindent\textbf{Integral generation.}
Take a general pencil of last equations on $B$, with smooth base $A$. There can be two nodes at one critical value. Keep both thimbles separately. Over a closed disc containing all critical values in its interior the total space is obtained up to homotopy from one fibre by attaching the middle thimbles. This is the Lefschetz handle theorem, also for coincident critical values by using disjoint balls or separating them locally. Thus its $H_d$ is the quotient of $H_d(Z,\Z)$ by all the individual vanishing spheres. Gluing back the regular cap has relative $H_{d+1}$ equal to $H_{d-1}(Z,\Z)$. Its boundary in the disc space is zero. In fact $H_{d-1}(A,\Z)\to H_{d-1}(Z,\Z)$ is onto by integral weak Lefschetz. Each such cycle sweeps a boundary which bounds over the original disc inside the product of the base locus with that disc. Equivalently its relative cap class lifts to the absolute class of the cycle times $\PP^1$ in the pencil blowup. But
\[
 H_d(\operatorname{Bl}_A B,\Z)=H_d(B,\Z)\oplus H_{d-2}(A,\Z)=0
\]
by weak Lefschetz. Hence the individual vanishing cycles span integrally. This step is needed to retain every odd prime.

On the diagonal sphere exchange has degree $(-1)^r=1$. Its transvection is supported on $L_+$. For an off-diagonal sphere $\delta$ put $v_\epsilon=\delta+\epsilon\sigma\delta$. The change on sign $\epsilon$ is
\[
              x\longmapsto \pm\tfrac12\langle x,v_\epsilon\rangle v_\epsilon
\]
where this formula denotes the increment. The two original integral pairings give integrality. The projected directions span over $\Q$ and modulo every odd prime.

\smallskip
\noindent\textbf{The two positive orbits.}
In diagonal coordinates $u+v,u-v$ take $u_i=0$ for $i\ne2$, $u_2+u_1^2-v_1^2=0$ and $\sum_{i=2}^r(u_i^2-v_i^2)=0$. The last equation becomes $v_1^4-\sum_{i=2}^r v_i^2=0$. Vary the constant and $u_1^2-v_1^2$ in the last equation. At four nearby roots $-b,-a,a,b$ the intervals give a chain of spheres. The adjacent tangent spaces at their common endpoint are real and imaginary in the remaining coordinates, hence meet once with sign. The central sphere is invariant and the outer spheres are exchanged. Orient the last by exchange from the first. Their sum pairs with the middle sphere with absolute value two. Both local collisions can be continued to general marked branches by the local argument of the lemma and irreducibility of the incidences. The pairing is a local intersection in the compact smooth fibre. In particular it remains nonzero at every odd prime.

Join directions that pair nontrivially. The components have mutually orthogonal spans and these are nondegenerate since together they span. A generating transvection preserves each component span. Meridians normally generate in the affine parameter space, and marking a general divisor gives one orbit of lines for each type in a given sign. Thus each orbit is in one component. The intersection of size two connects the positive orbits, and there is only one type on the negative side. This proves connectedness over $\Q$ and each odd prime field. In characteristic zero the Lie algebra contains the squares of these directions. Taking brackets gives their mixed symmetric products on edges and then along shortest paths, hence the whole symplectic Lie algebra. The supported positive group is normal in the positive projection and contains a nonzero transvection. Its closure is the whole positive group by simplicity of the Lie algebra.

\smallskip
\noindent\textbf{Two directions in the same lattice.}
Force two diagonal points $e_0,e_1$ by setting both corresponding diagonal entries of every form equal to zero. At either point the gradients are general and the residual quadratic matrix has just one prescribed zero on its diagonal. Such a matrix can be nonsingular by using a two by two off-diagonal block. Both conditions hold simultaneously by openness in the linear space. The two evaluations vary independently. The residue lemma with $q=d$ applies, since adjunction gives a generator through the nodes. Both meridians are supported on the positive factor.

For the negative projection take the ordered pairs $(e_0,e_1)$ and $(e_2,e_3)$ and their reverses. Choose the first two equations diagonal with radical the first and second pair respectively and nonzero remaining diagonal entries. Impose the two pair values on the other $r-1$ equations. At the first point the second gradient is nonzero on the two-dimensional radical of the first Hessian. Its kernel contains the entire nondegenerate complementary block and one radical line. The other gradients are arbitrary since the entry $23$ is unused there. Thus a general remaining $r$-space has nondegenerate quadratic restriction, including for $r=4$. The analogous open at the second point meets the first. In the full bilinear system vary entries $01,10$ of the first equation and $23,32$ of the second. Their differentials are the four smoothing coordinates. The four cycles are independent by the residue lemma, tested at a smooth symmetric parameter and continued into this larger complement. Back on the symmetric base there are two independent orbit smoothings. The two differences are independent and orthogonal, and the two meridians yield transvections in the negative projection. This also proves that both ranks are at least four.
Apply \cite{BDN} to the supported positive subgroup and the negative projection. The product index is the product of their indices. This proves the discrete finite-index assertion.

\smallskip
\noindent\textbf{Odd levels.}
We give the field argument since it includes three. In a nondegenerate symplectic space over a prime field of odd order take the closure of a connected spanning set of directions under nonzero scaling and the generated transvections. Call it $D$. It contains every nonzero combination of a nonorthogonal pair by taking powers, and stays connected. For independent orthogonal $u,v\in D$ find $w\in D$ pairing with both by shortening a shortest path, replacing adjacent interior vertices by a combination. If $w$ misses $u+v$, take a shortest path from $w$ to a direction pairing with $u+v$. All internal vertices miss $u+v$. Adding the penultimate vertex to the last shortens the path when its length exceeds one. Thus there is a neighbour $z$ pairing with $u+v$. Among $z+tw$ at most two parameters miss one of $u,v$ and none misses their sum. We have now a $w$ pairing with all three. Add $w$ to $u$, add $v$, and subtract $w$. All steps use nonorthogonal pairs. This gives $u+v$, hence every direction. Symplectic transvections generate the full group by symplectic elimination.

Both projections are therefore full modulo every odd prime. In the positive projection conjugate a supported diagonal transvection to every direction and take powers. This gives the whole supported positive group modulo that prime. For higher powers use the transvection powers at depth $j\ge1$. Modulo depth $j+1$ their increments span the symplectic Lie algebra, since the reduction of the directions gives all squares. This proves fullness at every prime power, first on the supported positive side and then on the negative projection. To isolate one prime in any modulus take powers of the original joint meridians congruent to one at that prime power and zero at all others. Their increments square to zero also on the joint rational lattice, hence on the integral lattices. This proves simultaneous fullness, and isolates odd parts even in the presence of a prescribed two-power modulus.

\subsection{The two-adic closure}
In the rest of the proof $d$ denotes a diagonal vanishing vector. Take all meridians, including their conjugates. Put
\[
 A_+=(1+\sigma)L,\quad A_-=(1-\sigma)L,\qquad
                p=c+\sigma c,\quad n=c-\sigma c.
\]
Work over $\Z_2$ henceforth. Both $A_\pm$ have integral half-pairing $[x,y]=\langle x,y\rangle/2$. The same notation applies to $[d,p]$ for diagonal directions. On the two signs a paired meridian is the transvection for the half-pairing along $p,n$ respectively. Write $D$ for the set of diagonal directions and use all pairs $(p,n)$, with sign choices immaterial. Then $A_-$ is spanned by the $n$, and $A_+$ by the $p$ and $2d$. Moreover
\[
                         [p,p']\equiv[n,n']\pmod 2 .
\]
The graph of pairs joined by odd half-pairing is connected. Indeed on $A_-/2A_-$ each paired generator adds its direction to an adjacent one and fixes the others. Diagonal generators act trivially there. If there were no edges all directions would coincide modulo two by transitivity, impossible by spanning and the negative rank at least four \cite{I}. Each direction has a neighbour by transitivity. Hence coincident reductions lie in the same component, and a generator preserves each component, since it either preserves the reduction or carries a neighbour to another neighbour of its own vertex. Transitivity proves connectedness.

Use the unimodular form to write symplectic Lie elements as symmetric tensors, with $x^2=x\otimes x$, $x\odot y=x\otimes y+y\otimes x$. Let $\mathcal U$ be the $\Z_2$-span in $\End(L\otimes\Z_2)$ of the increments of all meridians. It is invariant under their conjugations, and is spanned by
\[
                         d^2,\qquad (p^2+n^2)/2 .
\]
We prove
\[
                2\,\mathrm{TS}^2(A_+)+2\,\mathrm{TS}^2(A_-)
                              \ \subset\ \mathcal U ,
\tag{5}
\]
where $\mathrm{TS}^2$ denotes symmetric tensors inside the tensor square.

First every $p$ sees some $d$ with $[d,p]$ odd and conversely by the intersection of size one and transitivity. Conjugating $d$ by the paired meridian and its inverse gives $d\pm[d,p]p$. Adding and subtracting their squares gives $2p^2$ and $2d\odot p$ in $\mathcal U$ for such a pair. Now $2p\odot p'$ belongs for all pairs: on an edge conjugate $2p^2$ and subtract the two square terms, dividing by the odd pairing. Along a path conjugate $2p\odot p'$ by the next generator. The other mixed term involves just the last edge and is already available. Division by its odd pairing gives the desired next product. The same propagation starting with $2d\odot p$ gives $2d\odot p'$ for all $d,p'$.

For two diagonal directions $d,e$ it suffices to obtain $2d\odot e$. If $\langle d,e\rangle$ has valuation at most one use diagonal conjugation. Otherwise choose a $p$ with both $[d,p]$ and $[e,p]$ odd. Such a direction exists. Take a shortest path from the neighbours of $d$ to those of $e$ in the pair graph, using the half-pairings for these incidences. If the length is positive, conjugating the first vertex by the second gives their sum modulo two. It retains the first incidence and sees the third vertex if present, since a chord would shorten the path. For length one the sum sees both ends. This proves the claim. Replace $d$ by $d+[d,p]p$. Its pairing with $e$ has valuation one, and the already proved mixed terms give the assertion for $d,e$. This proves the positive inclusion in (5). Subtract $2p^2$ from four times a paired increment to get $2n^2$. The same edge and path calculation on the negative side proves (5).

Let $\mathfrak g$ be the integral centralizer of $\sigma$ in the symplectic Lie algebra. For an invariant symmetric tensor $X$ the sum
\[
           (1+\sigma)^{\otimes2}X+(1-\sigma)^{\otimes2}X=4X
\]
gives $8\mathfrak g\subset\mathcal U$ directly. To save a factor of two in passing to the group we use that $\mathcal U$ is a Lie lattice. In fact for generating increments $X,Y$,
\[
            (1+X)Y(1-X)=Y+[X,Y]-XYX .
\]
If $X$ is diagonal then $XYX$ is an integral multiple of $X$. If only $Y$ is diagonal interchange the roles. For two pairs, $XYX$ has the two coefficients of $X$ multiplied respectively by $-[p,p']^2$ and $-[n,n']^2$. Their difference is divisible by four by parity, so $XYX$ belongs to $\mathcal U$ by $2p^2\in\mathcal U$. This proves closure under brackets.

The closed group contains $\exp(4\mathcal U)$. Indeed for each generator $\exp(4aX)=1+4aX$ is available for $a\in\Z_2$. The logarithm of a product of such exponentials is their linear sum modulo $8\mathcal U$, and correcting by terms at depth $j\ge2$ gives the desired change modulo $2^{j+1}\mathcal U$. Here are denominator details. In the logarithm of a product of formal exponentials, coefficients at length $m$ have denominators of two-valuation at most $m-1$, by expanding the logarithm and using $v_2(l!)\le l-1$ on each nonempty factor. A homogeneous Lie term becomes a sum of nested brackets upon bracketing each word and dividing by $m$ by the Dynkin--Specht--Wever identity. Thus for $m\ge3$ its valuation on entries in $4\mathcal U$ is at least $m+1-v_2(m)\ge3$, tending to infinity. The quadratic term is half a bracket. A mixed term involving a correction gains another $j-2$ powers of two. Successive corrections therefore converge in the indicated lattice.

For $g\in G(5)$ its convergent matrix logarithm belongs to $32\mathfrak g$ by commutation and the symplectic adjoint identity, and hence to $4\mathcal U$. We have proved $G(5)$ is contained in the image closure. Finally a general affine line surjects on the fundamental group of the complement by the Zariski hyperplane theorem for complements. Its finite meridians give precisely (3), by Picard--Lefschetz. Thus (4) holds.

\subsection{From the closure to the discrete image}
The splitting $L_+\oplus L_-\subset L$ has cokernel killed by two because $2x=(1+\sigma)x+(1-\sigma)x$. Consequently $G_\Z$ has finite index in the product of the sign lattice groups. The finite-index theorem above and the congruence subgroup theorem of Bass, Milnor and Serre \cite{BMS} give an integer $m$ for which the kernel of reduction modulo $m$ on $L$ in $G_\Z$ lies in $\Gamma$. Indeed take the two intersections supported on the individual factors. Both symplectic ranks are at least two. In rational symplectic bases intersect each group with the standard integral symplectic group and apply the congruence subgroup theorem there. Clearing denominators on returning to $L_\pm$ gives congruence kernels in these intersections. A matrix congruent to the identity on $L$ is congruent at the same level on the saturated sign sublattices.

Write $m=2^a b$ with $b$ odd and increase $a$ to at least five. If $g\in G_\Z$ reduces into $F$, (4) gives a word agreeing with it modulo $2^a$. By odd-level surjectivity and isolation, a second word trivial modulo $2^a$ corrects the first modulo $b$. Their product agrees with $g$ modulo $m$, so $g$ belongs to $\Gamma$. This proves the asserted integral formula.
\end{proof}

\subsection*{Question}
Can the finite group in (4) be described intrinsically from the lattice with involution and its additional invariant tensors at two, without transporting the vanishing cycles of a pencil?

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.


\begin{thebibliography}{99}
\bibitem{BDN} J. Bajpai, D. Dona and M. Nitsche, Arithmetic monodromy in $\Sp(2n)$, arXiv:2209.07402, Lemma 1.
\bibitem{BMS} H. Bass, J. Milnor and J.-P. Serre, Solution of the congruence subgroup problem for $\mathrm{SL}_n$ ($n\ge3$) and $\Sp_{2n}$ ($n\ge2$), Publ. Math. IHES 33 (1967), 59--137.
\bibitem{BV} S. Bloch and P. Vanhove, The elliptic dilogarithm for the sunset graph, arXiv:1309.5865.
\bibitem{C} P. Candelas, X. de la Ossa, M. Elmi and D. van Straten, A one parameter family of Calabi--Yau manifolds with attractor points of rank two, JHEP 10 (2020), 202.
\bibitem{D} N. Dummigan, Modularity of a certain rank-2 attractor Calabi--Yau threefold, arXiv:2602.20188.
\bibitem{E} E. Ercan, Monodromy and Hodge classes on every equal-coefficient stratum of the Hulek--Verrill threefolds, Sections 2--3.
\bibitem{I} E. Ercan, Integral monodromy of symmetric sections, binary factorizations and reciprocal varieties, companion manuscript.
\bibitem{HV} K. Hulek and H. Verrill, On modularity of rigid and nonrigid Calabi--Yau varieties associated to the root lattice $A_4$, Nagoya Math. J. 179 (2005), 103--146.
\bibitem{M} G. A. Margulis, Discrete Subgroups of Semisimple Lie Groups, Springer, 1991.
\bibitem{Z} S. Zucker, Hodge theory with degenerating coefficients, Ann. of Math. 109 (1979), 415--476.
\end{thebibliography}
\end{document}